\documentclass[11pt]{amsart}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amssymb,amsmath,amsthm}
\usepackage[margin=1.15in]{geometry}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\newcommand{\F}{\mathbb{F}}
\newcommand{\C}{\mathbb{C}_\infty}
\DeclareMathOperator{\rad}{rad}
\title{A Nullstellensatz for affine equations}
\author{David Niedbala Giraudin}
\address{Independent researcher, France}
\thanks{ORCID 0009-0009-1526-1178}
\date{November 22, 2026}
\begin{document}
\begin{abstract}
For the Anderson ring $A=\C[T,\tau]$ acting on $\C[[T]]$, Grishkov and Logachev asked for an analogue of Hilbert's
Nullstellensatz: the relation between a left ideal $J$ and the ideal $I(V(J))$ of operators vanishing on its solutions.
We show that $V(J)$ is the solution set of a single operator, the radical $\rad(J)$ obtained from the minimal element of
$J$ by removing a left factor $\tau^k$, and that $I(V(J))$ is the saturation of $A\cdot\rad(J)$ when the extreme
coefficients of $\rad(J)$ do not vanish at $T=0$; an example shows that this condition cannot be dropped. We also answer
the two questions of Grishkov and Logachev on the sets $E(X)=V(I(X))$: in the regular case, $E(Y)=E(X)$ for all nonzero
$Y\in E(X)$ if and only if the minimal operator of $X$ is irreducible over $\C(T)$; and two such sets can meet without
one containing the other.
\end{abstract}
\maketitle

\section{Setting}
Let $\C$ be the completion of an algebraic closure of $\F_q((1/\theta))$; it is algebraically closed and perfect. Let
$A=\C[T,\tau]$ with $T$ central and $\tau a=a^q\tau$ for $a\in\C$, acting on $\C[[T]]$ and $\C((T))$ by
$\tau(\sum x_iT^i)=\sum x_i^qT^i$ \cite{GL23}. For a left ideal $J$ let $V(J)=\{X\in\C[[T]]:QX=0\ \forall Q\in J\}$, an
$\F_q[[T]]$-module; for $Z\subset\C[[T]]$ let $I(Z)=\{Q\in A:QZ=0\}$. The \emph{saturation} of $J$ is
$\bar J=\{Q\in A:DQ\in J\text{ for some }0\ne D\in\C[T]\}$, and $\min(J)$ is an element of $J$ of minimal
$\tau$-degree \cite[\S2]{GL23}. Grishkov and Logachev asked for the relation between $J$ and $I(V(J))$ \cite[Questions
2.1, 2.2]{GL23}, observed that $I(V(J))=\bar J$ fails for $J=A\tau$ \cite[2.9]{GL23}, and that
$V(I(X))\ne\F_q[[T]]X$ in general \cite[2.13, 2.14]{GL23}.

Write $\sigma$ for the automorphism of $\C(T)$ and $\C((T))$ raising the coefficients to the $q$-th power (it fixes $T$;
it is bijective since $\C$ is perfect). Then $\C(T)\{\tau\}$ and $\C((T))\{\tau\}$, with $\tau f=\sigma(f)\tau$, are skew
polynomial rings over fields with an automorphism, hence left and right Euclidean.

\begin{definition}
Every $0\ne P\in A$ can be written uniquely as $P=\tau^kP'$ with $P'=\sum_{\gamma=0}^dp_\gamma(T)\tau^\gamma\in A$,
$p_0p_d\ne0$ (as $\tau^k\sum c_\gamma\tau^{\gamma}=\sum\sigma^k(c_\gamma)\tau^{\gamma+k}$ and $\sigma$ is bijective). Put
$\rad(P)=P'$. We call $P'$ \emph{regular} if $p_0(0)p_d(0)\ne0$. For a left ideal $J\ne0$ put $\rad(J)=\rad(\min(J))$
(well defined up to a factor in $\C^\times$, by \cite[Lemma 2.3]{GL23} and Lemma \ref{lem:min}).
\end{definition}

\section{Solutions}
\begin{lemma}\label{lem:min}
Let $J\ne0$ be a left ideal and $P_0=\min(J)$. Then $\C(T)\{\tau\}J=\C(T)\{\tau\}P_0$, hence $\bar J=\overline{AP_0}$, and
$V(J)=V(\bar J)=V(P_0)=V(\rad(J))$.
\end{lemma}

\begin{proof}
Every element of $\C(T)\{\tau\}J$ is $D^{-1}Q$ with $Q\in J$ and $D\in\C[T]$ central, so the minimal $\tau$-degree in the
left ideal $\C(T)\{\tau\}J$ of the left principal ring $\C(T)\{\tau\}$ is $\deg P_0$, and $P_0$ generates it. Hence every
$Q\in J$ is $SP_0$ with $S\in\C(T)\{\tau\}$; with $D$ a common denominator of $S$, $DQ\in AP_0$, so $J\subset\overline{AP_0}$
and $\bar J=\overline{AP_0}$. If $DQ\in J$ and $X\in V(J)$ then $D\cdot QX=0$, so $QX=0$ since $\C[[T]]$ is a domain; thus
$V(\bar J)=V(J)$, and similarly $V(\overline{AP_0})=V(P_0)$. Finally $\tau^k$ is injective on $\C[[T]]$, so
$V(\tau^kP')=V(P')$.
\end{proof}

\begin{lemma}\label{lem:lang}
Let $P=\sum_{\gamma=0}^dp_\gamma\tau^\gamma\in A$ be regular. Then $V(P)$ is a free $\F_q[[T]]$-module of rank $d$, and for
an $\F_q[[T]]$-basis $X_1,\dots,X_d$ the matrix $B=(\tau^{i-1}X_j)_{i,j}$ lies in $GL_d(\C[[T]])$.
\end{lemma}

\begin{proof}
$X\mapsto Y=(X,\tau X,\dots,\tau^{d-1}X)$ identifies $V(P)$ with $W=\{Y\in\C[[T]]^d:\tau Y=CY\}$, where $C$ is the
companion matrix with last row $(-p_\gamma/p_d)_{\gamma<d}$; $C\in GL_d(\C[[T]])$ because $p_0(0)p_d(0)\neq0$. Write
$C\equiv C_0\bmod T$. The map $y\mapsto\sigma(y)-C_0y$ of $\C^d$ is an \'etale isogeny of $\mathbb G_a^d$ (its differential
$-C_0$ is invertible), hence surjective with kernel of order $q^d$, an $\F_q$-space of dimension $d$. An
$\F_q$-basis $y_1,\dots,y_d$ of the kernel is $\C$-linearly independent: in a relation $\sum\lambda_jy_j=0$ of minimal
length with $\lambda_1=1$, applying $\sigma$ gives $C_0\sum\sigma(\lambda_j)y_j=0$, hence $\sum\sigma(\lambda_j)y_j=0$, and
the difference is a shorter relation, so all $\lambda_j=\sigma(\lambda_j)\in\F_q$, a contradiction. Successive approximation modulo
$T^m$ lifts every solution modulo $T$ to $W$, and if $TZ\in W$ then $Z\in W$; so lifts of a basis modulo $T$ form an
$\F_q[[T]]$-basis of $W$, and $B\bmod T$ is invertible.
\end{proof}

\section{The Nullstellensatz}
\begin{theorem}\label{thm:NS}
Let $J\ne0$ be a left ideal of $A$.
\begin{enumerate}
\item $V(J)=V(\rad(J))$, and $I(V(J))\supset\overline{A\rad(J)}\supset\bar J$, with $\overline{A\rad(J)}=\bar J$ if and
only if $\min(J)$ has no left factor $\tau^k$, $k\ge1$.
\item If $\rad(J)$ is regular, then $I(V(J))=\overline{A\rad(J)}$, and $V(J)$ is free of rank $\deg_\tau\rad(J)$ over
$\F_q[[T]]$. Moreover $\overline{A\rad(J)}=\{Q:DQ\in A\rad(J)\text{ for some }D\in\C[T]\text{ with }D(0)\ne0\}$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) The first statement is Lemma \ref{lem:min}. As $\rad(J)$ annihilates $V(J)$, so does $\overline{A\rad(J)}$. Write
$\min(J)=\tau^kP'$; then $AP_0\subset AP'$, so $\bar J\subset\overline{AP'}$. Every element of $\bar J$ has $\tau$-degree
$\ge\deg\min(J)$ (multiplication by $D\in\C[T]$ preserves the $\tau$-degree), while $P'$ has degree $\deg\min(J)-k$; so
equality forces $k=0$.

(2) Let $P=\rad(J)$, of degree $d$, regular, and $Q\in I(V(J))=I(V(P))$. Right division in $\C((T))\{\tau\}$ (possible
over $\C[[T]]\{\tau\}$ since $p_d$ is a unit of $\C[[T]]$) gives $Q=SP+R$, $S,R\in\C[[T]]\{\tau\}$, $\deg R<d$. Then $R$
kills $V(P)$; writing $R=\sum_{i<d}r_i\tau^i$, this says $(r_0,\dots,r_{d-1})B=0$ with $B$ as in Lemma
\ref{lem:lang}, so $R=0$. Division in $\C(T)\{\tau\}$ gives $Q=S'P+R'$ with $S',R'\in\C(T)\{\tau\}$; by uniqueness of
division in $\C((T))\{\tau\}$, $S'=S$ and $R'=0$. So $S\in\C(T)\{\tau\}\cap\C[[T]]\{\tau\}$: its coefficients are rational
functions without pole at $0$, and a common denominator $D$ satisfies $D(0)\ne0$ and $DQ=(DS)P\in AP$. Hence
$I(V(J))\subset\overline{AP}$, with denominators prime to $T$; the reverse inclusions are clear. The rank is Lemma
\ref{lem:lang}.
\end{proof}

So, in the regular case, the analogue of ``$I(V(J))=\sqrt J$'' holds with the radical replaced by $\rad$, which
removes the left factor $\tau^k$ --- the analogue of the inseparable part, since $\tau^k$ has no nonzero solutions. For
operators without $T$ this is the classical theory of Ore's additive polynomials: the annihilator of the finite
$\F_q$-space of roots of $P'$ is generated by $P'$.

\begin{example}\label{ex:sharp}
(a) $J=A(\tau-T)$: $\rad(J)=\tau-T$ is not regular ($p_0(0)=0$). The equations are $x_k^q=x_{k-1}$, $x_0^q=0$, so
$V(J)=0$ and $I(V(J))=A\neq\bar J$, which contains no element of $\tau$-degree $0$. The regularity condition cannot be
dropped. This is the same phenomenon as $J=A\tau$ \cite[2.9]{GL23}, which Theorem \ref{thm:NS}(1) explains.

(b) $J=A(T\tau+1)$: not regular ($p_1(0)=0$). Here $x_k=-x_{k-1}^q$, so $V(J)=\{\sum_k(-1)^kx_0^{q^k}T^k:x_0\in\C\}$ is
not finitely generated over $\F_q[[T]]$; nevertheless $I(V(J))=\bar J$ (divide $Q$ by $T\tau+1$ in $\C(T)\{\tau\}$: the
remainder is a scalar in $\C(T)$ killing a nonzero series, hence $0$). So regularity is sufficient, not necessary.
\end{example}

\section{The sets $E(X)$}
For $0\ne X\in\C[[T]]$ put $E(X)=V(I(X))$ \cite[\S2]{GL23}. $I(X)$ is saturated (if $DQX=0$ then $QX=0$), $X\in E(X)$,
and $Y\in E(X)$ implies $I(X)\subset I(Y)$, hence $E(Y)\subset E(X)$. If $I(X)\ne0$, then $\min(I(X))$ has no left factor
$\tau^k$ with $k\ge1$ (else $\rad(\min(I(X)))\in I(X)$ would have smaller degree), so $\rad(I(X))=\min(I(X))$.

\begin{theorem}\label{thm:E}
Let $X\ne0$ with $I(X)\ne0$ and $P_0=\min(I(X))$ regular, of degree $d$. Then $E(Y)=E(X)$ for every nonzero $Y\in E(X)$ if
and only if $P_0$ is irreducible in $\C(T)\{\tau\}$.
\end{theorem}

\begin{proof}
If $P_0$ is irreducible and $0\ne Y\in E(X)$, then $P_0\in I(Y)$ and $\C(T)\{\tau\}I(Y)=\C(T)\{\tau\}P_Y$ with
$P_Y=\min(I(Y))$ (Lemma \ref{lem:min}), so $P_Y$ right-divides $P_0$; $\deg P_Y\ge1$ since $Y\ne0$, hence $\deg P_Y=d$,
$P_0=sP_Y$ with $s\in\C(T)^\times$, and $E(Y)=V(P_Y)=V(P_0)=E(X)$.

Conversely let $P_0=SR$ in $\C(T)\{\tau\}$ with $1\le e=\deg R<d$; clearing denominators we may take $R\in A$. Let
$M_P=\C((T))\{\tau\}/\C((T))\{\tau\}P$, with $\tau$ acting by left multiplication. The $\C[[T]]$-span $\Lambda$ of
$1,\tau,\dots,\tau^{d-1}$ is $\tau$-stable and $\tau$ induces an isomorphism $\sigma^*\Lambda\to\Lambda$ (the companion
matrix lies in $GL_d(\C[[T]])$). Since $\C((T))\{\tau\}P_0\subset\C((T))\{\tau\}R$, $M_R$ is a quotient of $M_{P_0}$; the
image $\Lambda'$ of $\Lambda$ is a $\tau$-stable lattice of rank $e$, and $\sigma^*\Lambda'\to\Lambda'$ is onto, hence an
isomorphism. As in Lemma \ref{lem:lang}, the semilinear system attached to $\Lambda'$ has a nonzero solution, which gives a
nonzero $\C((T))\{\tau\}$-linear map $\varphi:M_R\to\C((T))$ (its values $z$ on a basis of $\Lambda'$ only have to
satisfy $\sigma(z)=G^{\mathsf T}z$, $G$ the matrix of $\tau$); then $Y=\varphi(1)\ne0$ satisfies $RY=0$, and after
multiplication by a power of $T$ (which commutes with $A$) we may assume $Y\in\C[[T]]$. Since $DP_0=S''R$ with
$D\in\C[T]\setminus0$, $S''\in A$, we get $V(R)\subset V(P_0)$; so $Y\in V(R)\subset V(P_0)=E(X)$ and $E(Y)\subset V(R)$. But $V(R)\ne V(P_0)$: the vectors $(Z,\tau Z,\dots,\tau^{d-1}Z)$, $Z\in V(R)$, satisfy the
nonzero linear relation given by the coefficients of $R$, while for $Z\in V(P_0)$ they span $\C((T))^d$ by Lemma
\ref{lem:lang}. Hence $E(Y)\ne E(X)$.
\end{proof}

\begin{proposition}\label{prop:inter}
There are $X_1,X_2$ with $E(X_1)\cap E(X_2)\ne0$, $E(X_1)\not\subset E(X_2)$ and $E(X_2)\not\subset E(X_1)$.
\end{proposition}

\begin{proof}
Let $\omega\in\F_{q^2}\setminus\F_q$, $\eta\in\F_{q^3}\setminus\F_q$, and $f,g\in\F_q[[T]]$ transcendental over $\F_q(T)$.
Put $X_1=1+f\omega$, $X_2=1+g\eta$. Let $P_2=\tau^2+c_1\tau+c_0$ with $c_0,c_1\in\F_{q^3}$ chosen so that $P_21=P_2\eta=0$
(a Moore system, solvable since $1,\eta$ are $\F_q$-independent; $c_0\ne0$). Then $(\tau^2-1)X_1=0$ and $P_2X_2=0$, and
$\tau^2-1$, $P_2$ are regular with $V(\tau^2-1)=\F_q[[T]]\oplus\F_q[[T]]\omega$ and $V(P_2)=\F_q[[T]]\oplus\F_q[[T]]\eta$
(the right-hand sides are contained in the solution sets, are saturated, and have rank $2$, the rank of the solution
sets by Lemma \ref{lem:lang}). No operator of $\tau$-degree
$\le1$ in $A$ kills $X_1$: from $(a\tau+b)X_1=0$ we would get $\tau X_1/X_1=(1+f\omega^q)/(1+f\omega)\in\C(T)$, whence
$f\in\C(T)\cap\F_q[[T]]=\F_q(T)$ (a power series is rational over a field iff it is rational over the field of its
coefficients, by the Hankel determinant criterion), a contradiction; similarly for $X_2$. So $\min(I(X_1))$ and
$\min(I(X_2))$ have degree $2$ and, by Lemma \ref{lem:min}, $E(X_1)=V(\tau^2-1)$ and $E(X_2)=V(P_2)$. Since
$1,\omega,\eta$ are linearly independent over $\F_q$ ($\F_{q^2}\cap\F_{q^3}=\F_q$), comparing coefficients of $T^i$ gives
$E(X_1)\cap E(X_2)=\F_q[[T]]\ne0$, and neither contains the other.
\end{proof}

\begin{remark}
In Proposition \ref{prop:inter}, $\tau^2-1=(\tau+1)(\tau-1)$ is reducible and $Y=1\in E(X_1)$ has $E(Y)=\F_q[[T]]$, as
Theorem \ref{thm:E} predicts.
\end{remark}

\section*{Status}
Lemmas \ref{lem:min}, \ref{lem:lang}, Theorems \ref{thm:NS}, \ref{thm:E}, Example \ref{ex:sharp} and Proposition
\ref{prop:inter} are proved here. Lemma \ref{lem:min} reproves \cite[Lemma 2.6, Corollary 2.7]{GL23}. The novelty of these
statements has not been checked beyond a search of the literature. No computation is needed. These results have not been
checked by anyone else.

\subsection*{Acknowledgements}
The writing was carried out with the assistance of Claude (Anthropic).

\end{document}